\documentclass[11pt,letterpaper]{article}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[hmargin=1.04in,top=0.94in,bottom=1in]{geometry}
\usepackage{xcolor}
\definecolor{ink}{HTML}{184D63}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,pdftitle={Continuity of the magnetization in layered Ising models in four and more dimensions},pdfauthor={Yan Ru Pei},pdfkeywords={Ising model, layered couplings, random layers, critical point, continuity, infrared bound, reflection positivity, surface transition}}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}
\newcommand{\V}{\mathbb V}
\newcommand{\T}{\mathbb T}
\newcommand{\cH}{\mathcal H}
\newcommand{\free}{\mathrm{f}}
\newcommand{\hor}{\mathrm{hor}}
\newcommand{\ver}{\mathrm{ver}}
\newcommand{\bk}[1]{\langle #1\rangle}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\title{\bfseries Continuity of the magnetization in layered Ising models\\ in four and more dimensions}
\author{Yan Ru Pei\\[2pt]\small\href{mailto:yanrpei@gmail.com}{\texttt{yanrpei@gmail.com}}}
\date{December 24, 2026\\[3pt]\small\url{https://doi.org/10.5281/zenodo.25628459}}
\begin{document}
\maketitle
\begin{abstract}
We consider ferromagnetic nearest-neighbour Ising models on \(\Z^k\times\N\) and \(\Z^k\times\Z\), \(k\ge3\), whose couplings are positive and invariant under horizontal translations, but may depend on the height in any way. We assume that the horizontal couplings are bounded below by a positive constant at an unbounded set of heights, in both directions for \(\Z^k\times\Z\). We prove that the plus state is a continuous function of the couplings, where convergence of the couplings means convergence at every edge. In particular, the magnetization of every layer is a continuous function of the temperature and vanishes at the critical point, if the critical temperature is finite. This includes models with random layers. For the semi-infinite model with a surface coupling and a bulk coupling it gives a proof of a result that Ge, Li, Mei and Xia stated with the proof omitted: the magnetization vanishes on the surface, special and ordinary transition lines. The proof combines the infrared bound of Fr\"ohlich, Simon and Spencer, applied in one layer, with a recent theorem on the free state of layered models. For layered models in three dimensions the question remains open.
\end{abstract}

\section{Introduction}

The magnetization of the nearest-neighbour Ising model on \(\Z^d\) vanishes at the critical temperature. For \(d=3\) this is a theorem of Aizenman, Duminil-Copin and Sidoravicius \cite{ADS}, and for \(d=2\) and \(d\ge4\) it was known before, see the references there. Their proof has two parts. The first part uses random currents. It shows that the magnetization vanishes if the free state has no long-range order. The second part is the infrared bound of Fr\"ohlich, Simon and Spencer \cite{FSS}. It shows that the free state has no long-range order at the critical point, and it needs reflection positivity.

In this paper we consider models in which the couplings depend on one coordinate, the height. Examples are models with a surface or a defect plane and models with random layers. The first part of the argument is known for such models \cite{Free}. For the second part we use the infrared bound only for the \(k\) horizontal directions, in one layer. For this it does not matter how the couplings depend on the height, but we need \(k\ge3\).

\subsection{Results}

Let \(k\ge1\), let \(\N=\{0,1,2,\dots\}\), and let \(\V\) be \(\Z^k\times\N\) or \(\Z^k\times\Z\) with nearest-neighbour edges. The last coordinate of a vertex is its \emph{height}. An edge is horizontal if its ends have the same height, and vertical otherwise. We consider the Ising model with spins \(\sigma_x=\pm1\), \(x\in\V\), and with formal Hamiltonian \(-\sum_{e=xy}J_e\sigma_x\sigma_y\). The inverse temperature is included in the couplings \(J_e\ge0\), and there is no magnetic field. We say that \(J=(J_e)\) is \emph{layered} if it is invariant under the translations by \((t,0)\), \(t\in\Z^k\). Then \(J\) is given by the numbers \(J_{h,i}\), the coupling of the edges in direction \(i\in\{1,\dots,k\}\) at height \(h\), and by the couplings of the vertical edges between the heights \(h\) and \(h+1\). Let \(\bk\cdot_J^\free\), \(\bk\cdot^+_J\) and \(\bk\cdot^-_J\) be the infinite-volume states with free, plus and minus boundary conditions. We use the following assumption.
\begin{enumerate}
\item[(H)] \(J\) is layered, and \(J_e>0\) for every edge \(e\). There are \(\delta>0\) and a set \(\cH\) of heights such that \(J_{h,i}\ge\delta\) for all \(h\in\cH\) and all \(i\). The set \(\cH\) is unbounded above and, if \(\V=\Z^k\times\Z\), also unbounded below.
\end{enumerate}

\begin{theorem}\label{th:main}
Let \(k\ge3\), let \(J\) satisfy \textup{(H)}, and let \(J^{(n)}\ge0\) be layered couplings with \(J^{(n)}_e\to J_e\) for every edge \(e\). Then \(\bk\cdot^+_{J^{(n)}}\to\bk\cdot^+_J\) weakly. In particular \(\lim_n\bk{\sigma_x}^+_{J^{(n)}}=\bk{\sigma_x}^+_J\) for all \(x\in\V\).
\end{theorem}

The couplings \(J^{(n)}\) need not satisfy (H), and the convergence need not be uniform in the height. For even correlations continuity was proved in \cite{Free} for all \(k\ge1\). For the magnetization it was proved there under an additional condition, which excludes the points where the magnetization could jump. The new part of Theorem~\ref{th:main} is that there are no such points for \(k\ge3\): if the magnetization vanishes for all \(J^{(n)}\), then it vanishes for \(J\).

The first consequence concerns the dependence on the temperature. Let \(J\) satisfy (H), and let \(\beta_c=\inf\{\beta>0:\bk{\sigma_x}^+_{\beta J}>0\}\). This does not depend on \(x\), because all couplings are positive. By a comparison with one layer \(\beta_c<\infty\) if \(k\ge2\), and \(\beta_c>0\) if the couplings are bounded, by a comparison with a homogeneous model. It is possible that \(\beta_c=0\). For example, if on \(\Z^k\times\N\) the coupling between the heights \(h\) and \(h+1\) is at least \(h+1\), then \(\bk{\sigma_0}^+_{\beta J}\ge\prod_{h\ge0}\tanh(\beta(h+1))>0\) for every \(\beta>0\), by Griffiths' inequality.

\begin{corollary}\label{co:beta}
Let \(k\ge3\), and let \(J\) satisfy \textup{(H)}. For every \(x\in\V\) the function \(\beta\mapsto\bk{\sigma_x}^+_{\beta J}\) is continuous on \((0,\infty)\). If \(\beta_c>0\), then \(\bk{\sigma_x}^+_{\beta_cJ}=0\) for all \(x\), and there is only one Gibbs state at \(\beta_c\).
\end{corollary}

For \emph{random layers}, the couplings \(J_{h,i}\) and the vertical couplings are random, and they are constant in each layer. In two dimensions such a model was introduced and solved by McCoy and Wu \cite{MW}. If the vectors formed by the couplings of the layers are independent and identically distributed with positive entries, then (H) holds almost surely, because \(\min_iJ_{h,i}\) exceeds some \(\delta>0\) with positive probability. The same is true for stationary ergodic sequences of layers with positive entries. So for almost every realization of the couplings Corollary~\ref{co:beta} holds, for all temperatures simultaneously. In three and more dimensions the transition of models with random layers is expected to be smeared, see Vojta \cite{Vo}, who considers planar defects: rare thick regions with strong couplings can order when the rest of the system is still disordered, and for bounded couplings the average magnetization is exponentially small near the transition. In the model of McCoy and Wu the transition is sharp. The smearing does not contradict Corollary~\ref{co:beta}. Since all couplings are positive, all layers are magnetized at the same temperatures, and if \(\beta_c>0\), then \(\beta_c\) is the end of the tail.

The lower bound on the horizontal couplings in (H) cannot be omitted, even in this corollary. In \cite[Proposition~9]{FW}, with \(q=2\), there are positive layered couplings on \(\Z^k\times\N\), for every \(k\ge1\), with \(0<\beta_c<\infty\) and with a positive magnetization at \(\beta_c\). To compare the conventions one has to shift the heights and to take half of the couplings there, since the parameter of the random-cluster model is \(1-e^{-2J_e}\) for the Ising model and \(1-e^{-\beta J_e}\) in \cite{FW}. In this example the horizontal couplings decay with the height, and the vertical couplings are not bounded. We do not know whether the lower bound is needed for bounded couplings.

The second consequence concerns the \emph{semi-infinite model}. Here \(\V=\Z^k\times\N\), \(d=k+1\), the edges in the bottom layer \(\Z^k\times\{0\}\) have the coupling \(J>0\), and all other edges have the coupling \(K>0\). We write \(\bk\cdot_{J,K}\). Let \(K_c(d)\) be the critical coupling of the homogeneous model on \(\Z^d\), and let
\[
 J_c(K)=\inf\{J>0:\bk{\sigma_0}^+_{J,K}>0\}\quad(0<K\le K_c(d)),\qquad J_{sp}=\lim_{K\uparrow K_c(d)}J_c(K).
\]
The function \(J_c\) is nonincreasing, and \(J_c(K)\ge K_c(d)>0\) by a comparison with the homogeneous model. For \(d\ge3\) also \(J_c(K)\le K_c(d-1)<\infty\), by a comparison with the bottom layer. So \(K_c(d)\le J_{sp}<\infty\). The transitions at the points \((J_c(K),K)\) with \(K<K_c(d)\), at \((J_{sp},K_c(d))\), and at \((J,K_c(d))\) with \(J<J_{sp}\) are called the surface, the special and the ordinary transition.

\begin{corollary}\label{co:semi}
Consider the semi-infinite model with \(d\ge4\). The state \(\bk\cdot^+_{J,K}\) is a continuous function of \((J,K)\in(0,\infty)^2\). At the surface transition, at the special transition and at the ordinary transition the magnetization is \(0\), and there is only one Gibbs state. Moreover \(J_c(K_c(d))=J_{sp}\).
\end{corollary}

Except for the continuity in the ordered region, this corollary is stated by Ge, Li, Mei and Xia \cite[(1.14) to (1.16)]{GLMX}. They say that it follows by an adaptation of \cite{ADS} with the infrared bound in the horizontal directions, and they omit the details. Our proof uses the same bound, and it uses \cite{Free} in place of a direct adaptation of \cite{ADS}. The same statements hold, with the same proof, for a defect plane in \(\Z^d\), \(d\ge4\), that is, for \(\V=\Z^k\times\Z\) with the coupling \(J\) at height \(0\) and \(K\) elsewhere, if \(J_c\) and \(J_{sp}\) are defined in the same way.

The infrared bound also gives a quantitative statement. Let
\[
 g_k(t)=\int_{[-\pi,\pi]^k}\frac{\cos(p\cdot t)}{2\sum_{i=1}^k(1-\cos p_i)}\,\frac{dp}{(2\pi)^k}\qquad(t\in\Z^k,\ k\ge3)
\]
be the Green function of the lattice Laplacian on \(\Z^k\).

\begin{theorem}\label{th:green}
Let \(k\ge3\), and let \(J\ge0\) be layered. Let \(h\) be a height with \(j:=\min_iJ_{h,i}>0\) and with \(\bk{\sigma_{(0,h)}}_J^+=0\). Then for every \(v:\Z^k\to[0,\infty)\) with finite support
\[
 \sum_{s,t\in\Z^k}v_sv_t\,\bk{\sigma_{(s,h)}\sigma_{(t,h)}}^\free_J\ \le\ \frac1j\sum_{s,t\in\Z^k}v_sv_t\,g_k(s-t) .
\]
In particular the average of \(\bk{\sigma_{(s,h)}\sigma_{(t,h)}}_J^\free\) over \(s,t\in\{1,\dots,r\}^k\) is at most \(C_k/(j\,r^{k-2})\), where \(C_k\) depends only on \(k\).
\end{theorem}

The bound does not depend on the couplings outside the layer. For \(v=\mathbf 1_{\{0\}}\) it says that \(j\le g_k(0)\). So a layer with \(\min_iJ_{h,i}>g_k(0)\) is always magnetized, which also follows from the infrared bound for the model on \(\Z^k\) and Griffiths' inequality.

\subsection{What remains open}

For \(k\le2\) the integral that defines \(g_k(0)\) diverges, and the proof gives nothing. For \(k=2\), that is, in three dimensions, we do not know in general whether the magnetization vanishes at the critical point. For the semi-infinite model this is the first open problem in \cite{GLMX}. By \cite{Free} the magnetization at the critical point is positive if and only if the free state has long-range order there.

For the homogeneous quantum Ising model on \(\Z^d\) Bj\"ornberg \cite{Bj} proved that the magnetization vanishes at the critical point, for the ground state if \(d\ge2\) and for positive temperatures if \(d\ge3\), with an infrared bound and an adaptation of \cite{ADS}. The infrared bound in the horizontal directions only is not new. Jiang and Lang \cite{JL} use it for columns of spins, with an arbitrary law of a single column, to show that there is no roughening transition for \(d\ge4\). We found no earlier version of Theorem~\ref{th:main} for couplings that depend on the height, except for the semi-infinite model as described above.

\subsection{What the proof rests on}

We use two results of \cite{Free}, which are quoted in Section~\ref{se:pre}. That paper is a preprint of the present author, and it has not been refereed. It uses a theorem on the uniqueness of infinite clusters from another preprint \cite{U}. The example after Corollary~\ref{co:beta} is from a third preprint of the author, \cite{FW}, which is not used in the proofs. Theorem~\ref{th:green} does not depend on any of these preprints.

\section{Preliminaries}\label{se:pre}

For finite \(\Lambda\subset\V\) let \(\bk\cdot^\free_{\Lambda,J}\) and \(\bk\cdot_{\Lambda,J}^+\) be the Gibbs states in \(\Lambda\) with free and plus boundary conditions. We use Griffiths' inequalities \cite{Gr,KS}, in short GKS. The expectation of a product \(\sigma_A=\prod_{x\in A}\sigma_x\) does not decrease if a coupling is increased or if spins are fixed to be \(+1\). So for finite \(A\) the numbers \(\bk{\sigma_A}^\free_{\Lambda,J}\) increase and the numbers \(\bk{\sigma_A}^+_{\Lambda,J}\) decrease when \(\Lambda\) increases, and
\begin{equation}\label{eq:gks}
 \bk{\sigma_A}^\free_J=\sup_\Lambda\bk{\sigma_A}^\free_{\Lambda,J}\ \le\ \bk{\sigma_A}^+_J=\inf_\Lambda\bk{\sigma_A}^+_{\Lambda,J} .
\end{equation}
If all couplings are positive, then \(\bk{\sigma_x}_J^+\ge\bk{\sigma_x\sigma_y}_J^+\bk{\sigma_y}_J^+\) shows that the magnetization is positive at all vertices or at none. By the FKG inequality, see \cite[Chapter~3]{FV}, every Gibbs state is between the minus state and the plus state in the sense of stochastic domination. So if \(\bk{\sigma_x}_J^+=0\) for all \(x\), then there is only one Gibbs state.

\begin{proposition}[\cite{Free}]\label{pr:free}
Let \(k\ge1\), and let \(J\) satisfy \textup{(H)}.
\begin{enumerate}
\item[\textup{(a)}] For all \(x,y\in\V\) we have \(\bk{\sigma_x\sigma_y}_J^\free=\bk{\sigma_x\sigma_y}_J^+\).
\item[\textup{(b)}] Let \(J^{(n)}\ge0\) be couplings with \(J_e^{(n)}\to J_e\) for all \(e\). Suppose that there are layered couplings \(J'\ge0\) with \(\bk{\sigma_x}_{J'}^+>0\) for some \(x\) and with \(J^{(n)}_e\ge J'_e\) for all \(e\) and \(n\). Then \(\bk\cdot_{J^{(n)}}^+\to\bk\cdot_J^+\) weakly.
\end{enumerate}
\end{proposition}

These are parts of Theorem~1 and Theorem~3 in \cite{Free}.

\section{The infrared bound in one layer}

Let \(J\ge0\) be layered. Let \(L\ge4\) be even, and let \(\T=\T_L=(\Z/L\Z)^k\times I_L\) with \(I_L=\{0,\dots,L\}\) for \(\V=\Z^k\times\N\) and \(I_L=\{-L,\dots,L\}\) for \(\V=\Z^k\times\Z\). We consider the Ising model on \(\T\) with the couplings \(J\). It is periodic in the horizontal directions and has free boundary conditions at the top and at the bottom. Let \(\bk\cdot_\T\) be its Gibbs state. We fix a height \(h\) with \(J_{h,i}>0\) for all \(i\), and take \(L\ge|h|\). We write \(\sigma_t\) for \(\sigma_{(t,h)}\), \(t\in(\Z/L\Z)^k\), and
\[
 E(p)=2\sum_{i=1}^kJ_{h,i}(1-\cos p_i),\qquad \T^*=\Bigl\{p\in\tfrac{2\pi}L\Z^k:\ -\pi<p_i\le\pi\Bigr\}.
\]

\begin{lemma}\label{le:ir}
For all \(p\in\T^*\setminus\{0\}\) we have \(\displaystyle\Bigl\langle\Bigl|\sum_t\sigma_te^{ip\cdot t}\Bigr|^2\Bigr\rangle_\T\le\frac{L^k}{E(p)}\).
\end{lemma}

\begin{proof}
This is the argument of \cite{FSS}, see also \cite[Chapter~10]{FV}. We give it in full, because the couplings may depend on the direction and the height. The proof shows that no symmetry in the vertical direction is needed. Let \(u\) be a real function on \(\T\) that vanishes outside the layer at height \(h\), and let
\[
 W(u)=\sum_\sigma\exp\Bigl(\sum_{\ver}J_e\sigma_x\sigma_y-\tfrac12\sum_\hor J_e(\sigma_x+u_x-\sigma_y-u_y)^2\Bigr).
\]
The sums in the exponent are over the vertical and the horizontal edges \(e=xy\) of \(\T\). We first show that \(W(u)\le W(0)\).

\emph{Reflections.} We cut \(\T\) by the two planes \(x_i=a+\frac12\) and \(x_i=a+\frac L2+\frac12\), where \(1\le i\le k\) and \(a\in\Z/L\Z\). Let \(\T_+\) and \(\T_-\) be the two halves, and let \(\theta\) be the reflection that exchanges them. It preserves the couplings. The only edges between the two halves are the horizontal edges \(\{x,\theta x\}\) that are cut by the planes. All vertical edges are inside one of the halves. For an edge \(c=\{x,\theta x\}\) with \(x\in\T_+\) and real \(a_c\), \(b_c\) we use
\[
 e^{-\frac12J_c(a_c-b_c)^2}=\int e^{is(a_c-b_c)}\,\gamma_c(ds),
\]
where \(\gamma_c\) is the centred Gaussian law with variance \(J_c\), which is the point mass at \(0\) if \(J_c=0\). With \(a_c=\sigma_x+u_x\) and \(b_c=\sigma_{\theta x}+u_{\theta x}\) we get \(W(u)=\int A_+(s)\,\overline{A_-(s)}\,\prod_c\gamma_c(ds_c)\). Here \(A_+(s)\) is the sum over the spins in \(\T_+\) of the exponential of the terms inside \(\T_+\) times \(\prod_ce^{is_c(\sigma_x+u_x)}\), and \(A_-(s)\) is obtained in the same way from \(\T_-\), if we identify the spins in \(\T_-\) with spins in \(\T_+\) by \(\theta\). Let \(u^+\) be the function that agrees with \(u\) on \(\T_+\) and is invariant under \(\theta\), and define \(u^-\) in the same way with \(\T_-\). By the Cauchy--Schwarz inequality
\begin{equation}\label{eq:rp}
 W(u)^2\le W(u^+)\,W(u^-).
\end{equation}

\emph{The maximum of \(W\).} The function \(W\) is continuous and depends only on the differences \(u_x-u_y\) for the edges \(xy\) at height \(h\). If the absolute value of one of these differences tends to infinity, then \(W(u)\) tends to \(0\), because \(J_{h,i}>0\). The layer is connected, so \(W\) has a maximum. Among the \(u\) where it is attained, we choose one for which the number \(N(u)\) of edges \(xy\) at height \(h\) with \(u_x\ne u_y\) is as small as possible. Suppose that \(N(u)>0\). We choose the planes so that they cut an edge with \(u_x\ne u_y\). Let \(N_\pm\) be the number of the edges with \(u_x\ne u_y\) inside \(\T_\pm\). Then \(N_++N_-<N(u)\). By \eqref{eq:rp} \(W\) is also maximal at \(u^+\) and at \(u^-\). An edge \(\{x,\theta x\}\) does not count for these functions, so \(N(u^\pm)=2N_\pm\). One of these numbers is at most \(N_++N_-<N(u)\), and this contradicts the choice of \(u\). So \(N(u)=0\), \(u\) is constant on the layer, and \(W(u)=W(0)\) is the maximum.

\emph{The second order.} Let \(X=\sum J_e(\sigma_x-\sigma_y)(u_x-u_y)\) and \(D=\sum J_e(u_x-u_y)^2\), where the sums are over the edges at height \(h\). Since \(-\frac12J_e(\sigma_x-\sigma_y)^2=J_e\sigma_x\sigma_y-J_e\), we have for real \(\lambda\)
\[
 1\ \ge\ \frac{W(\lambda u)}{W(0)}=\bigl\langle e^{-\lambda X}\bigr\rangle_\T\,e^{-\lambda^2D/2} .
\]
By the symmetry under a change of all signs \(\bk X_\T=0\). The terms of order \(\lambda^2\) give \(\bk{X^2}_\T\le D\). Now let \(u_t=\cos(p\cdot t)\) or \(u_t=\sin(p\cdot t)\) in the layer. The sum over the neighbours of \(t\) in the layer of the coupling times \(u_t-u_{t'}\) is \(E(p)u_t\). By a summation by parts \(X=E(p)\sum_tu_t\sigma_t\) and \(D=E(p)\sum_tu_t^2\). So \(E(p)\bk{(\sum_tu_t\sigma_t)^2}_\T\le\sum_tu_t^2\), and the claim follows if we add the two inequalities for the cosine and the sine.
\end{proof}

\begin{lemma}\label{le:zero}
If \(\bk{\sigma_{(0,h)}}_J^+=0\), then \(L^{-k}\sum_t\bk{\sigma_0\sigma_t}_{\T_L}\to0\) as \(L\to\infty\), \(L\) even.
\end{lemma}

\begin{proof}
For \(r\ge0\) let \(Q_r\subset\V\) be the set of the vertices \((t,h')\) with \(\max_i|t_i|\le r\) and \(|h'-h|\le r\), and let \(m_r=\bk{\sigma_{(0,h)}}_{Q_r,J}^+\). By \eqref{eq:gks} \(m_r\to0\) as \(r\to\infty\). Let \(|t|\le L/2\) be the distance between \(t\) and \(0\) in \((\Z/L\Z)^k\) in the maximum norm. Suppose that \(|t|\ge2\), let \(r=\lfloor|t|/2\rfloor-1\), and suppose that \(L\ge4|h|\). Then \(\T\) contains a copy of \(Q_r\) around \((0,h)\) and another one around \((t,h)\), both with all of their neighbours. The two copies are disjoint, and there is no edge between them, because \(2r+2\le|t|\). We fix all spins of \(\T\) outside of the two copies to be \(+1\). By GKS the correlation of \(\sigma_0\) and \(\sigma_t\) does not decrease. After this the spins in the two copies are independent. So
\[
 \bk{\sigma_0\sigma_t}_\T\ \le\ m_{\lfloor|t|/2\rfloor-1}^2\qquad(2\le|t|\le L/2).
\]
For every \(R\) the number of \(t\) with \(|t|\le R\) is at most \((2R+1)^k\). Hence the average of the left side over \(t\) tends to \(0\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:green}]
Let \(v\) be as in the theorem, and let \(\hat v(p)=\sum_tv_te^{ip\cdot t}\). Let \(\Lambda\subset\V\) be finite. If \(L\) is large, then \(\Lambda\) and the support of \(v\) can be regarded as subsets of \(\T_L\), and \(\bk{\sigma_s\sigma_t}_{\Lambda,J}^\free\le\bk{\sigma_s\sigma_t}_{\T_L}\) for \((s,h),(t,h)\in\Lambda\) by GKS. The state \(\bk\cdot_\T\) is invariant under horizontal translations, so the Fourier coefficients \(\hat\sigma(p)=\sum_t\sigma_te^{ip\cdot t}\), \(p\in\T^*\), are orthogonal, and
\[
 \sum_{s,t}v_sv_t\bk{\sigma_s\sigma_t}_\T=L^{-2k}\sum_{p\in\T^*}|\hat v(p)|^2\bk{|\hat\sigma(p)|^2}_\T
 \le\hat v(0)^2L^{-k}\sum_t\bk{\sigma_0\sigma_t}_\T+L^{-k}\sum_{p\in\T^*\setminus\{0\}}\frac{|\hat v(p)|^2}{E(p)} .
\]
We used Lemma~\ref{le:ir} for \(p\ne0\). By Lemma~\ref{le:zero} the first term on the right tends to \(0\) as \(L\to\infty\). For the second term we note that \(1-\cos p_i\ge2p_i^2/\pi^2\) for \(|p_i|\le\pi\), so \(E(p)\ge4j|p|_2^2/\pi^2\). Since \(k\ge3\), the terms with \(|p|_2\le\varepsilon\) contribute at most \(C\hat v(0)^2\varepsilon^{k-2}/j\), where \(C\) depends only on \(k\), and the sum over the other \(p\) converges to the corresponding integral. So the second term converges to \(\int|\hat v(p)|^2E(p)^{-1}(2\pi)^{-k}dp\). As \(E(p)\ge2j\sum_i(1-\cos p_i)\), this is at most \(j^{-1}\sum_{s,t}v_sv_tg_k(s-t)\). The first claim follows if we let first \(L\to\infty\) and then \(\Lambda\uparrow\V\).

Now let \(v=r^{-k}\mathbf 1_{\{1,\dots,r\}^k}\). Then \(|\hat v(p)|\le\prod_i\min(1,\pi/(r|p_i|))\) for \(p\in[-\pi,\pi]^k\), because \(|\sin(p_i/2)|\ge|p_i|/\pi\). With \(p=u/r\) we get
\[
 \int_{[-\pi,\pi]^k}\frac{|\hat v(p)|^2}{2\sum_i(1-\cos p_i)}\frac{dp}{(2\pi)^k}\ \le\ r^{2-k}\int_{\R^k}\frac{\pi^2}{4|u|_2^2}\prod_{i=1}^k\min\Bigl(1,\frac{\pi^2}{u_i^2}\Bigr)\frac{du}{(2\pi)^k} .
\]
The last integral is finite for \(k\ge3\).
\end{proof}

\section{Proofs of Theorem~\ref{th:main} and the corollaries}

\begin{proof}[Proof of Theorem~\ref{th:main}]
\emph{Step 1: limits of couplings without magnetization.} Suppose first that \(\bk{\sigma_x}_{J^{(n)}}^+=0\) for all \(x\) and all \(n\). We show that \(\bk{\sigma_x}_J^+=0\) for all \(x\). We fix a height \(h\) and write again \(\sigma_t=\sigma_{(t,h)}\). Since \(J^{(n)}_{h,i}\to J_{h,i}>0\), there is \(j>0\) such that \(J^{(n)}_{h,i}\ge j\) for all \(i\) and all large \(n\). Let \(B=\{1,\dots,r\}^k\). By Theorem~\ref{th:green}
\[
 \frac1{|B|^2}\sum_{s,t\in B}\bk{\sigma_s\sigma_t}_{J^{(n)}}^\free\le\frac{C_k}{j\,r^{k-2}}
\]
for all large \(n\). For finite \(\Lambda\) the function \(J\mapsto\bk{\sigma_s\sigma_t}_{\Lambda,J}^\free\) is continuous. By \eqref{eq:gks} \(\bk{\sigma_s\sigma_t}_J^\free=\sup_\Lambda\lim_n\bk{\sigma_s\sigma_t}_{\Lambda,J^{(n)}}^\free\le\liminf_n\bk{\sigma_s\sigma_t}_{J^{(n)}}^\free\). So the last bound also holds for \(J\). On the other hand \(\bk{\sigma_s\sigma_t}_J^\free=\bk{\sigma_s\sigma_t}_J^+\ge\bk{\sigma_s}_J^+\bk{\sigma_t}_J^+=(\bk{\sigma_0}_J^+)^2\) by Proposition~\ref{pr:free}(a), GKS and translation invariance. Hence \((\bk{\sigma_0}_J^+)^2\le C_k/(j\,r^{k-2})\) for all \(r\). Since \(k\ge3\), we get \(\bk{\sigma_0}_J^+=0\).

\emph{Step 2: the general case.} Suppose that \(\bk{\sigma_x}_J^+=0\) for all \(x\). Every weak limit point of the states \(\bk\cdot_{J^{(n)}}^+\) is a Gibbs state for \(J\), because the conditional probabilities in finite sets depend continuously on finitely many couplings. There is only one Gibbs state for \(J\), and it is \(\bk\cdot_J^+\). By compactness \(\bk\cdot_{J^{(n)}}^+\to\bk\cdot_J^+\).

Now suppose that \(\bk{\sigma_x}_J^+>0\) for some \(x\). For \(N\ge1\) let \(J'^{(N)}_e=\inf_{n\ge N}J^{(n)}_e\). These couplings are layered and nonnegative, and \(J'^{(N)}_e\to J_e\) as \(N\to\infty\). If the magnetization for \(J'^{(N)}\) vanished at all vertices for every \(N\), then by Step~1, applied to the sequence \((J'^{(N)})_N\), it would vanish for \(J\). So there is an \(N\) for which it does not vanish at all vertices. Since \(J^{(n)}\ge J'^{(N)}\) for \(n\ge N\), the claim follows from Proposition~\ref{pr:free}(b).
\end{proof}

\begin{proof}[Proof of Corollary~\ref{co:beta}]
For \(\beta>0\) the couplings \(\beta J\) satisfy (H), so the continuity follows from Theorem~\ref{th:main}. If \(\beta_c>0\), then the magnetization is \(0\) for \(\beta<\beta_c\), and by continuity also at \(\beta_c\). Then there is only one Gibbs state, as we saw in Section~\ref{se:pre}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{co:semi}]
The model satisfies (H) with \(\cH=\{1,2,\dots\}\) and \(\delta=K\), so the continuity follows from Theorem~\ref{th:main}. Let \((J,K)\) be a point of one of the three transitions. If \(0<J'<J\) and \(0<K'<K\), then \(K'<K_c(d)\) and \(J'<J_c(K')\), because \(J_c\) is nonincreasing and \(J_c\ge J_{sp}\) on \((0,K_c(d))\). So the magnetization is \(0\) at \((J',K')\). By continuity it is \(0\) at \((J,K)\). In particular it is \(0\) at \((J_{sp},K_c(d))\), so \(J_c(K_c(d))\ge J_{sp}\). The other inequality holds because \(J_c\) is nonincreasing on \((0,K_c(d)]\).

For a defect plane the proof is the same.
\end{proof}

\section*{AI assistance}
AI tools were used to find the proofs, search the literature, carry out separate informal checks of the arguments and draft the manuscript. These checks do not constitute peer review or formal verification.

\end{document}